\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The Cube Locally Maximizes the Isotropic Constant among Origin-Symmetric Convex Bodies},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\BM}{d_{\mathrm{BM}}}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[The cube is a local maximizer]{The Cube Locally Maximizes the Isotropic Constant among Origin-Symmetric Convex Bodies}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25671062}{December 26, 2026, 23:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/BCZCM.CQVCS}{mathpreprints.org/BCZCM.CQVCS}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
The sharp slicing conjecture states that no origin-symmetric convex body has a larger isotropic constant than the cube, that is, $L_K\le1/\sqrt{12}$. We prove that in every dimension $n\ge2$ the cube is a strict local maximizer, up to invertible linear maps: every such body $K\subset\mathbb R^n$ at Banach--Mazur distance at most $1+10^{-6}/n$ from the cube satisfies this bound, with equality exactly when $K$ is a parallelepiped. No assumption on the faces of $K$ is needed.
The entropy form of the conjecture states that the gap $G(X)=2h(X)-n\log12-\log\det\operatorname{Cov}(X)$ is never negative for random vectors $X$ in $\mathbb R^n$ with an even log-concave density, where $h$ is the differential entropy. For the uniform law on $K$ the gap is $-2n\log(\sqrt{12}L_K)$. We prove $G(X)\ge0$ whenever two superlevel sets of the density are close enough, in an explicit sense, to one common cube. In each fixed dimension this covers all even log-concave laws with densities in a weak neighborhood of the uniform law on any centered parallelepiped.
In both results the gap is at least an absolute positive constant times the total variation distance $d$ from the law to the uniform laws on centered parallelepipeds. Conversely, $G(X)\le12nd$ for every even log-concave law with a density and $d\le1/(6n)$. Cutting off the corners of the cube shows that the first power of $d$ is optimal in both bounds and a factor of order $n$ is necessary in the second.
For even log-concave densities with identity covariance and $0<d<1/(64n^2)$, the squared quadratic Wasserstein distance to the nearest rotated cube with identity covariance is at most $Cd^{1+2/n}$ if $n\ge3$ and $Cd^2\log(e+1/d)$ if $n=2$, with an absolute constant $C$. In a smaller total variation neighborhood the same bounds hold with $G(X)$ in place of $d$. These rates are sharp in each fixed dimension. Both conjectures remain open in general.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/BCZCM.CQVCS}{mathpreprints.org/BCZCM.CQVCS} and \href{https://github.com/david44hello/paper_cube_local_maximizer_isotropic_constant/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-26, 23:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25671062}{doi:10.5281/zenodo.25671062} (latest \href{https://doi.org/10.5281/zenodo.25671061}{25671061}) \textperiodcentered{} \href{https://github.com/david44hello/paper_cube_local_maximizer_isotropic_constant/tree/v1}{GitHub v1}
\item \textbf{2026-12-27, 19:00 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25695233}{doi:10.5281/zenodo.25695233} \textperiodcentered{} \href{https://github.com/david44hello/paper_cube_local_maximizer_isotropic_constant/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_cube_local_maximizer_isotropic_constant/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and results}

For a convex body $K\subset\R^n$ write $|K|$ for its volume, $U_K$ for the uniform probability on $K$, and $\Cov(U_K)$ for the covariance matrix of a random point with this law. The isotropic constant of $K$ is
\[
 L_K=\left(\det\Cov(U_K)/|K|^2\right)^{1/(2n)} .
\]
It does not change under invertible affine maps, and for the cube it equals $1/\sqrt{12}$. The sharp slicing conjecture for symmetric bodies states that no origin-symmetric convex body has a larger isotropic constant than the cube, that is, $L_K\le 1/\sqrt{12}$, see Fradelizi and Mar\'in Sola \cite[Conjecture 1]{FMS}. Ball \cite[p.~83]{Ball} already named $1/12$ as a possible bound for the corresponding inertia constants.

The conjecture has an entropy form. For a random vector $X$ in $\R^n$ with density $f$ we define the gap
\[
 G(X)=2h(X)-n\log12-\log\det\Cov(X),\qquad h(X)=-\int_{\R^n}f\log f,
\]
with natural logarithms and $0\log0=0$. The entropy form states that $G(X)\ge0$ for every even log-concave probability density \cite[Conjecture 4(ii)]{FMS}. For a convex body we write $G(K)=G(U_K)=-2n\log(\sqrt{12}\,L_K)$, so for uniform laws the two inequalities are the same.

In this paper we prove both inequalities near the cube, with a lower bound on the gap.
\begin{itemize}
\item Among origin-symmetric convex bodies the cube strictly maximizes the isotropic constant locally, modulo invertible linear maps, in every dimension $n\ge2$. We give an explicit neighborhood and a linear lower bound on the gap (Theorem~\ref{th:body}).
\item For the entropy inequality, with the same type of lower bound, it suffices that two superlevel sets of the density are close enough to one common cube. The density may have unbounded support (Theorem~\ref{th:density}).
\item Conversely the gap is at most $12n$ times the total variation distance to the uniform laws on centered parallelepipeds, when this distance is at most $1/(6n)$ (Theorem~\ref{th:upper}). We determine the optimal powers of the distance in the lower and in the upper bound, and in a lower bound on the gap in terms of Banach--Mazur distance (Corollary~\ref{cor:near} and Proposition~\ref{prop:sharp}).
\item We derive sharp local estimates in quadratic transport distance, including the logarithmic correction in dimension two, in Theorem~\ref{th:transport}.
\end{itemize}

Throughout, $Q_n=[-1,1]^n$, $n\ge2$, convex bodies are compact with nonempty interior, and we use upper semicontinuous representatives of full-dimensional log-concave densities. Write
\[
 d(X)=\inf_{P}\TV(X,U_P),\qquad d(K)=d(U_K),
\]
where $P$ ranges over the nonsingular linear images of $Q_n$, which we call centered parallelepipeds, and $\TV$ is half the $L^1$ distance between densities. We identify random vectors with their laws in these expressions. Both $G$ and $d$ are invariant under invertible linear maps. For $K=-K$ we use
\[
 \BM(K,Q_n)=\inf\{\lambda\ge1:Q_n/\lambda\subset AK\subset Q_n,\ A\in\mathrm{GL}(n)\}.
\]
The infimum is attained by compactness, since the inclusions bound the norms of $A$ and $A^{-1}$ along a minimizing sequence. We allow equality in $\subset$. The constants in $\lesssim$, $\gtrsim$ and $\asymp$ are absolute.

\begin{theorem}\label{th:body}
Let $n\ge2$ and let $K=-K$ be a convex body in $\R^n$ with $\BM(K,Q_n)\le 1+10^{-6}/n$. Then
\[
 G(K)\ge c\,d(K)
\]
for an absolute $c>0$. In particular $|K|^2\ge 12^n\det\Cov(U_K)$, that is, $L_K\le1/\sqrt{12}$, with equality exactly for centered parallelepipeds.
\end{theorem}

In terms of the isotropic constant the first bound says $L_K\le e^{-c\,d(K)/(2n)}/\sqrt{12}$.

\begin{theorem}\label{th:density}
Let $X$ have an even log-concave density $f$ in $\R^n$, $n\ge2$. Set $K_t=\{x:f(x)\ge e^{-t}f(0)\}$, $s=10^{-7}/n$ and $\eta=10^{-6}/(32n)$. Suppose that for some invertible linear map $T$
\[
 (1+\eta)^{-1}Q_n\subset TK_s\subset TK_1\subset Q_n .
\]
Then $G(X)\ge c\,d(X)$ for an absolute $c>0$. Moreover $G(X)=0$ exactly for uniform laws on centered parallelepipeds.
\end{theorem}

\begin{theorem}\label{th:upper}
Let $X$ have an even log-concave density in $\R^n$, $n\ge2$, with $d=d(X)<1/(3n)$. Then
\[
 G(X)\le(4n+4)d-\log(1-3nd).
\]
In particular $G(X)\le12nd$ if $d\le1/(6n)$.
\end{theorem}

\begin{corollary}\label{cor:near}
For $s,\eta$ as in Theorem~\ref{th:density}, every $X$ with an even log-concave density and
\[
 d(X)<(s/16)(\eta/8)^n
\]
satisfies the hypothesis of Theorem~\ref{th:density} on the two superlevel sets. Hence, with $c$ from that theorem,
\[
 c\,d(X)\le G(X)\le12n\,d(X).
\]
In each fixed dimension these conclusions hold in a weak neighborhood of the uniform law on any centered parallelepiped within the even log-concave laws with densities.
\end{corollary}

\begin{proposition}\label{prop:sharp}
For $K$ as in Theorem~\ref{th:body} and $\tau=\BM(K,Q_n)-1$ we have $G(K)\ge c(\tau/8)^n$ for an absolute $c>0$. In each fixed dimension the exponent $n$ in this lower bound cannot be decreased. In Corollary~\ref{cor:near} the exponent one on $d(X)$ cannot be decreased in the lower bound or increased in the upper bound, even for uniform laws on origin-symmetric convex bodies. The factor $n$ in the upper bound of Corollary~\ref{cor:near} cannot be replaced by $o(n)$ uniformly in dimension.
\end{proposition}

\paragraph{What was known.}
In dimension two the inequality $L_K\le1/\sqrt{12}$ is known for all origin-symmetric convex bodies by work of Bisztriczky and B\"or\"oczky \cite{BB}, as discussed in \cite[p.~4]{FMS}. In this dimension our local bound adds the control of the distance to parallelepipeds.

Kipp \cite[Theorems 1.3 and 1.4]{Kipp} derived necessary conditions for symmetric polytopes that maximize the isotropic constant locally among symmetric bodies. In particular, an isotropic zonotope that is such a local maximizer and has a cubical zone must be a cube. Kipp points out that it was not known whether local maximizers as in these theorems exist \cite[p.~3]{Kipp}. Theorem~\ref{th:body} gives such an example for Kipp's Theorem 1.4 in every dimension $n\ge2$, since a cube in isotropic position is a zonotope and every zone of it is cubical. We compare the cube with every symmetric body in a neighborhood, without any assumptions on the faces.

In \cite{Goel} we prove that the slicing conjecture above is equivalent to its entropy form, when each is stated in all dimensions and together with its equality cases. In \cite{GoelB} we bound the absolute value of the entropy difference between an even isotropic log-concave law and the cube by powers of their transport distance and of a fourth moment deficit, for all such laws and without deciding the sign. Here we decide the sign near the cube. The present paper uses neither of these results.

\paragraph{Method and what is new.}
A linear change of coordinates cancels the affine part of the gauge on each face of the reference cube. We control the remaining oscillation in mean by a weighted integral of curvature, with no dependence on the face dimension. A signed radial calculation then bounds this curvature by the gap.

Fradelizi and Mar\'in Sola \cite[Proposition 5.1(i) and Lemma 5.1]{FMS} used bodies with cube fibers of increasing dimension to derive the functional inequality from the geometric one in all higher dimensions. We instead take a single product with a cube of dimension $n$ and apply Ball's radial moment construction \cite[Theorem~5 and proof of Theorem~7]{Ball} in dimension $2n$. An estimate on the heights of its cube sections transfers the linear bound to the original density.

The new steps are the simultaneous choice of coordinates on all faces, the estimate of the mean oscillation on a face by curvature with constants that do not depend on the dimension, the signed radial comparison, the control of the heights of the cube sections, and the examples that show sharpness. Our results leave both conjectures open in general.

\section{Choosing coordinates on the cube faces}\label{sec:fit}

We prove a version of Theorem~\ref{th:body} that specifies the approximating parallelepiped. For a matrix $B$ let $\|B\|_\infty=\max_i\sum_j|B_{ij}|$.

\begin{proposition}\label{prop:fit}
Let $K=-K$ be a convex body in $\R^n$, $n\ge2$, and suppose
\[
 (1+t)^{-1}Q_n\subset K\subset Q_n,\qquad 0<t\le10^{-6}/n .
\]
There exists a matrix $A$ with $\|A-I\|_\infty\le32t$ such that, for $P=AQ_n$,
\begin{equation}\label{eq:symdiff}
 \frac{|K\triangle P|}{|P|}\le C G(K)
\end{equation}
with an absolute constant $C$. The matrix $A$ can be chosen to commute with every signed permutation preserving $K$.
\end{proposition}

The first variation on a face detects the curvature of the radial gauge, but vanishes on affine functions. We choose the linear map so that every face has zero mean error and zero weighted mean slopes. We will then use the curvature to control both the second-order terms and the volume of the symmetric difference.

We interpret derivatives of Lipschitz functions almost everywhere. Write $k(x)=\|x\|_K$, so $\|x\|_\infty\le k(x)\le(1+t)\|x\|_\infty$. On the positive face $i$ let $\theta_i=1$, with the other coordinates $z=(z_j)_{j\ne i}$ uniform on $[-1,1]^{n-1}$. Write $\E$ for this expectation and put $W_j=1-z_j^2$.

\begin{lemma}\label{lem:frame}
With the assumptions of Proposition~\ref{prop:fit}, one can choose $A$ with the stated norm and symmetry properties so that $f(z)=k(A\theta)-1$ on each face satisfies
\begin{equation}\label{eq:center}
 \E f=0,\qquad \E W_j^2\partial_j f=0\quad(j\ne i),\qquad |f|\le34t .
\end{equation}
\end{lemma}

\begin{proof}
Write $A=I+B$ with $\|B\|_\infty\le32t$. This ensures invertibility and the bound on $|f|$. For a given $B$ define on the positive face $i$
\[
 b(z)=k(A\theta)-(A\theta)_i .
\]
The function $b$ is convex and Lipschitz, with
$0\le b\le(1+t)(1+32t)-(1-32t)\le66t$.
When $\|z\|_\infty\le1-64t$ the positive coordinate $(A\theta)_i$ attains $\|A\theta\|_\infty$, so $b\le2t$.

For any convex Lipschitz function $g$ on this face,
\begin{equation}\label{eq:slopes}
 \sum_j W_j|\partial_j g|\le 2\operatorname{osc} g\quad\text{a.e.}
\end{equation}
Indeed at a differentiability point move by $W_j\operatorname{sgn}(\partial_j g)/2$ simultaneously in every free coordinate and use the supporting plane inequality. This is possible since $W_j/2\le1-|z_j|$. For $g=b$ the sum is thus at most $132t$. On $\|z\|_\infty\le1-128t$ it is at most $8t$, by moving instead by $W_j\operatorname{sgn}(\partial_j b)/4$ and staying in the region where $b\le2t$. The excluded strip has probability at most $128nt$.

Define the new row $i$ by
\[
 B'_{ii}=-\E b,\qquad B'_{ij}=-\frac{15}{8}\E W_j^2\partial_j b\quad(j\ne i).
\]
Its absolute row sum is at most
\[
 2t+66t(128nt)+\tfrac{15}{8}\big(8t+132t(128nt)\big)<32t .
\]
This update is continuous since $\E W_j^2\partial_j b=4\E z_j W_j b$ by integration by parts. It commutes with conjugation by signed permutations preserving $K$. Indeed permutations relabel the faces and the free coordinates. Under a sign change with signs $\sigma_j$ the new argument on face $i$ has coordinates $\sigma_i\sigma_j z_j$, using evenness to return to the positive face. Thus the diagonal updates are unchanged and each off-diagonal update acquires the factor $\sigma_i\sigma_j$. The same calculation applies to the combined signed permutation, using invariance of $k$ under that permutation.

Restrict the closed matrix ball to the subspace commuting with the group. Brouwer's theorem gives a fixed point. Since $f=b+B_{ii}+\sum_{j\ne i}B_{ij}z_j$ and $\E W_j^2=8/15$, the two cancellations follow. Negative faces follow by evenness.
\end{proof}

\section{Curvature estimates on a face}\label{sec:curvature}

In this section we use the uniform probability on $[-1,1]^m$ for arbitrary $m\ge1$. Put
\[
 W_i=1-z_i^2,\quad W=\operatorname{diag}(W_i),\quad
 D=3|z|^2-m,\quad L(f)=\E[D f],\quad
 \beta_i=\tfrac{15}{8}\E W_i^2\partial_i f .
\]
For smooth $f$, two integrations by parts give
\begin{equation}\label{eq:facehessian}
 H=W \nabla^2 f W,\qquad \E\tr H=4L(f),
\end{equation}
since $W_i^2$ and its first derivative vanish at the endpoints and $(W_i^2)''=4(3z_i^2-1)$. Here $\nabla^2 f$ denotes the Hessian. In particular $L(f)\ge0$ for smooth convex $f$. For general convex Lipschitz functions we pass to the limit on the $L(f)$ side of this identity using the approximation below.

\begin{lemma}\label{lem:facebounds}
For every convex Lipschitz $f$ of oscillation at most $\delta$ one has
\begin{equation}\label{eq:facesquare}
 \E|W(\nabla f-\beta)|^2\le380\delta L(f),\qquad
 \E|f-\E f-\beta\cdot z|^2\le1520\delta L(f).
\end{equation}
Moreover,
\begin{equation}\label{eq:faceone}
 \E|W(\nabla f-\beta)|+\E|f-\E f-\beta\cdot z|\le C L(f).
\end{equation}
Here $C$ is absolute and all vector norms inside expectations are Euclidean.
\end{lemma}

\subsection{Product estimates}
Use coordinates $u_i=\operatorname{arctanh}z_i$. Then $\nabla_u f=W\nabla_z f$, and the law of $u$ is the product of densities $r(v)=1/(2\cosh^2 v)$. Weighting by $W_i^2/\E W_i^2$ changes just one density to a multiple of $\cosh^{-6}v$. For either product probability $\nu$ we use a variance inequality and, when zero is a median, an absolute deviation inequality.
\begin{equation}\label{eq:facecheeger}
 \Var_\nu F\le4\int|\nabla_u F|^2\,d\nu,\qquad
 \int |F|\,d\nu\le5\int|\nabla_u F|\,d\nu
.
\end{equation}
We give the details for bounded Lipschitz functions.

For either one-dimensional density $\rho$, the ratio $\int_v^\infty\rho/\rho(v)$ is at most one for $v\ge0$. For $r$ the ratio is $1/(1+\tanh v)$ and increasing the exponent to six reduces it. Integrating the derivative of $g^2$ for $g=F-F(0)$ on the two half-lines and using Fubini gives $\int g^2\rho\le2\int|gg'|\rho$. Cauchy--Schwarz gives the variance bound in one dimension. Tensorization by conditional variance proves the first estimate.

For the second we follow Ledoux's semigroup approach to Buser's inequality \cite{LedouxA,LedouxB}. Write $d\nu\propto e^{-U}du$ and let $P_a$ be the symmetric diffusion semigroup of $\Delta-\nabla U\cdot\nabla$. The drift is smooth, bounded in each fixed dimension and globally Lipschitz. The derivative of the diffusion flow driven by the same Brownian motion contracts, since its variational equation has coefficient $-\nabla^2 U\preceq0$. Hence $|\nabla P_a g|^2\le P_a|\nabla g|^2$. Differentiating $P_v[(P_{a-v}g)^2]$ and integrating gives
\[
 2a|\nabla P_a g|^2\le P_a(g^2)-(P_a g)^2 .
\]
For $|g|\le1$ integrate $\int\nabla F\cdot\nabla P_v g\,d\nu$ from zero to $a$. The resulting dual bound is
\[
 \|F-P_a F\|_{L^1(\nu)}\le\sqrt{2a}\int|\nabla F|\,d\nu .
\]
For smooth bounded $g$ this is direct, and the general case follows by approximation. For an indicator of probability $b$, the left side equals twice its pairing with $(I-P_a)$ applied to it. This is at least $2(1-e^{-a/4})b(1-b)$ by the first estimate of \eqref{eq:facecheeger} along the flow.

For $F\ge0$ with $\nu(F>0)\le1/2$, apply the dual bound to $\min(1,(F-v)_+/\epsilon)$ and integrate in $v>0$. The integrated gradient cost is at most $\int|\nabla F|\,d\nu$. As $\epsilon\downarrow0$ the truncations converge to the respective indicators. Fatou's lemma and the indicator lower bound give
\[
 (1-e^{-a/4})\int F\,d\nu\le\sqrt{2a}\int|\nabla F|\,d\nu .
\]
Take $a=4$ and use the two parts of a function with median zero separately to prove \eqref{eq:facecheeger}.

\subsection{The quadratic and linear bounds}
\begin{proof}[Proof of Lemma~\ref{lem:facebounds}]
First suppose $f$ is smooth on the closed cube. Let $\mu_i$ be a median of $g_i=\partial_i f$ under the probability weighted by $W_i^2/\E W_i^2$. By \eqref{eq:slopes},
\[
 \sum_i|\mu_i|\le \tfrac{30}{8}\E\sum_i W_i^2 |g_i|\le \tfrac{15}{2}\delta .
\]
Under the same weighted law, $(g_i-\mu_i)|g_i-\mu_i|$ has median zero. Its gradient in $u$ has length $2|g_i-\mu_i||H_{i:}|/W_i$, where $H_{i:}$ is row $i$ of $H$. Multiply the absolute deviation estimate of \eqref{eq:facecheeger} by $\E W_i^2$ and sum to obtain
\[
 \E\sum_i W_i^2(g_i-\mu_i)^2
 \le10\E\sum_i |W_i(g_i-\mu_i)|\,|H_{i:}|
 \le95\delta\,\E\tr H=380\delta L(f).
\]
Indeed the sum of $|W_i(g_i-\mu_i)|$ is at most $(2+15/2)\delta$, and each row norm is bounded by the trace since $H\succeq0$. The weighted means $\beta_i$ minimize the left side among constants. Applying the variance estimate to $f-\beta\cdot z$ gives \eqref{eq:facesquare}.

\medskip
\noindent\textit{The linear bounds.}
To avoid a dimension factor when summing the absolute deviations of the derivatives we divide their signed squares by a common length. We also modify the weights near the endpoints to control derivatives of this length.

Fix $\gamma=1/1000$ and set $a_i=\min(1,W_i/\gamma)$. If $F$ is bounded and Lipschitz and has median zero under the probability with weight $a_i^2/\E a_i^2$, then
\begin{equation}\label{eq:faceclip}
 \E a_i^2|F|\le10\E a_i^2|\nabla_u F|.
\end{equation}
Indeed only the $i$-th marginal of the original product in $u$ changes. Its new upper tail divided by its density is at most one on the positive half-line since the weight decreases there. For the original marginal the ratio is at least $1/2$. Matching upper tail probabilities thus gives an increasing transport from the original marginal to the new one with derivative at most two, also on the negative half-line by reflection. Pulling back to the original product proves \eqref{eq:faceclip} by \eqref{eq:facecheeger}.

Let $\ell_i$ be a median of $\partial_i f$ for this new weight. For $\epsilon>0$ write
\[
 v_i=\partial_i f-\ell_i,\qquad q_i=a_i v_i,\qquad
 R=(\epsilon^2+|q|^2)^{1/2},\qquad A_i=q_i^2/R .
\]
In the $u$ coordinates,
\[
 \partial_{u_j}q_i=S_{ij}+\one_{\{i=j\}} b_i q_i,\qquad
 S_{ij}=(a_i/W_i)H_{ij},\qquad b_i=-2z_i\one_{\{W_i<\gamma\}}
\]
almost everywhere. The Frobenius norm of the matrix $(S_{ij})$ satisfies
$\|S\|_{\mathrm F}\le\gamma^{-1}\tr H$. In particular
\[
 |\nabla_u R|\le\gamma^{-1}\tr H+2\sum_i\one_{\{W_i<\gamma\}}A_i .
\]
Apply \eqref{eq:faceclip} to $v_i|v_i|/R$, which has median zero by its sign and is bounded Lipschitz for each $\epsilon>0$. After multiplying out the derivative, Cauchy--Schwarz on the rows gives
\begin{align}
 \E\sum_i A_i
 &\le10\E\left[2\sum_i \frac{|q_i|}{R}|S_{i:}|+
                 \frac{|q|^2}{R^2}|\nabla_u R|\right] \notag\\
 &\le30\gamma^{-1}\E\tr H+20\E\sum_i\one_{\{W_i<\gamma\}} A_i .
 \label{eq:faceerror}
\end{align}

To absorb the last term we use the sign of the weight derivative. Its contribution to $\operatorname{sgn}(u_i)\partial_{u_i} A_i$ equals
\[
 \operatorname{sgn}(u_i)b_i A_i(2-q_i^2/R^2)\le0 .
\]
Hence with $S_{:i}$ denoting column $i$,
\[
 \operatorname{sgn}(u_i)\partial_{u_i} A_i
 \le B_i:=2|q_i||S_{ii}|/R+(q_i^2/R^2)|S_{:i}|,\qquad
 \sum_i B_i\le3\gamma^{-1}\tr H.
\]
We claim
\begin{equation}\label{eq:faceouter}
 \E[\one_{\{W_i<\gamma\}}A_i]\le4\gamma\,\E A_i+\E B_i .
\end{equation}
Fix the other coordinates. For $v=u_i>0$ with $\cosh^{-2}v<\gamma$, use
$A_i(v)\le A_i(t)+\int_t^v B_i(x)\,dx$.
Average $t$ under $r$ restricted to $[0,\operatorname{arctanh}(1/2)]$, an interval of probability $1/4$. The positive tail in $v$ has probability $(1-\sqrt{1-\gamma})/2\le\gamma$. Thus the first term costs at most $4\gamma$ times the integral of $A_i$ on that interval. For the second use Fubini and $\int_x^\infty r\le r(x)$ for $x\ge0$. The same argument applies to the negative half-line. Adding the two bounds proves \eqref{eq:faceouter}, since they use disjoint parts of the integrals.

By \eqref{eq:faceerror} and \eqref{eq:faceouter},
\[
 (1-80\gamma)\E\sum_i A_i\le90\gamma^{-1}\E\tr H.
\]
Let $\epsilon\downarrow0$ to obtain $\E|q|\lesssim L(f)$. Since $W_i\le a_i$, the same holds for $\E|Wv|$. Also $|\beta-\ell|\le(15/8)\E|W^2v|\le(15/8)\E|Wv|$. This proves the gradient estimate in \eqref{eq:faceone}. Use the second bound in \eqref{eq:facecheeger} for $f-\beta\cdot z$ minus its median, then replace the median by the mean at a cost of at most two.

For a convex Lipschitz $f$, contract the argument slightly toward zero and mollify inside the original cube. The resulting smooth convex functions have no larger oscillation and a common Lipschitz bound. They converge uniformly and their gradients converge at differentiability points of $f$. Thus the estimates with weighted means pass to the limit by dominated convergence.
\end{proof}

\section{The radial comparison and sharpness}

\begin{proof}[Proof of Proposition~\ref{prop:fit} and Theorem~\ref{th:body}]
Take $A$ from Lemma~\ref{lem:frame} and put $K'=A^{-1}K$. On a given face use the notation of Lemma~\ref{lem:facebounds} with $m=n-1$. By \eqref{eq:center}, both $\E f$ and $\beta$ vanish. Set $\delta=68t$ so that $|f|,\operatorname{osc}f\le\delta$ and $n\delta\le68\cdot10^{-6}$. For $j>0$ define
\[
 \phi_j(y)=\frac{1-(1+y)^{-j}}j .
\]
For $|y|\le\delta$ we have
\[
 \phi'_{n+2}(y)\ge1-(n+3)\delta,\qquad \phi''_{n+2}(y)\ge-2(n+3),
 \qquad 0\le \phi_n(y)-\phi_{n+2}(y)\le2y^2 .
\]
Indeed the difference is the oriented integral of $(2v+v^2)(1+v)^{-n-3}$ from zero to $y$, and $(1-\delta)^{-n-4}\le e^{2(n+4)\delta}<1.01$.

Apply \eqref{eq:facehessian} to $\phi_{n+2}(f)$ and use the chain rule. For convex smooth $f$ this gives
\[
 \E[D \phi_{n+2}(f)]\ge [1-(n+3)\delta]L(f)-\tfrac{n+3}{2}\E|W\nabla f|^2 .
\]
It holds also for the original $f$ by the approximation in Lemma~\ref{lem:facebounds}, since this inequality only requires convergence of the values and first derivatives. Using \eqref{eq:facesquare} now gives
\begin{equation}\label{eq:facegap}
 \begin{aligned}
 &\E[D \phi_{n+2}(f)]-(n+2)\E[\phi_n(f)-\phi_{n+2}(f)]\\
 &\qquad\ge [1-191(n+3)\delta-3040(n+2)\delta]L(f)
 \ge \tfrac12 L(f) .
 \end{aligned}
\end{equation}
The last inequality uses $n+3\le 5n/2$ and $n+2\le2n$.

From now on $\E$ also averages over a uniformly chosen face. Let $\bar L$ be the average of $L(f)$ over faces. Write
\[
 a=1-\frac{|K'|}{|Q_n|},\qquad
 q=1-\frac{\int_{K'} |x|^2\,dx}{\int_{Q_n} |x|^2\,dx}.
\]
Both quantities may be negative. The point $r\theta$ is uniform in $Q_n$ if $r$ is independent with density $nr^{n-1}$ on $(0,1)$, by the Jacobian on each face cone. The boundary of $K'$ on this ray is at $r=(1+f)^{-1}$. Since $3|\theta|^2=n+2+D$ and the mean squared radius of $Q_n$ is $n/3$, integration in $r$ gives
\[
 a=n\E \phi_n(f),\qquad q=\E[(n+2+D)\phi_{n+2}(f)] .
\]
The average left side of \eqref{eq:facegap} is $q-(1+2/n)a$. Hence by scalar convexity,
\[
 1-q\le1-(1+2/n)a-\bar L/2\le(1-a)^{1+2/n}-\bar L/2 .
\]
We have $3\tr\Cov(U_{K'})/n=(1-q)/(1-a)$. The arithmetic-geometric mean inequality on the eigenvalues and $-\log(1-x)\ge x$ give
\[
 G(K)=G(K')\ge n\log\frac{(1-a)^{1+2/n}}{1-q}
 \ge\frac{n\bar L}{2(1-a)^{1+2/n}} .
\]
Here $1-a=\E(1+f)^{-n}$ is bounded above and below by absolute positive constants. By \eqref{eq:faceone},
\[
 \frac{|K\triangle P|}{|P|}
 =\frac{|K'\triangle Q_n|}{|Q_n|}
 =\E\left|(1+f)^{-n}-1\right|\le2n\E|f|\lesssim n\bar L .
\]
This proves the proposition. Since $\TV(U_K,U_P)=1-|K\cap P|/\max(|K|,|P|)$, it also proves the theorem after the initial change of variables in the definition of $\BM$, with $t=10^{-6}/n$ in Proposition~\ref{prop:fit}. If $G(K)=0$, the symmetric difference has zero volume, so the two convex bodies coincide. The converse follows by linear invariance.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sharp}]
First suppose $d(K)^{1/n}<1/16$. Take a centered parallelepiped $P$ with $r=\TV(U_K,U_P)^{1/n}<1/16$ and transform $P$ to $Q_n$. We may assume $r>0$ since otherwise the bodies coincide. By the overlap formula,
\[
 |Q_n\setminus K|\le r^n |Q_n|,\qquad
 |K\setminus Q_n|\le \frac{r^n}{1-r^n}|Q_n| .
\]
For every vertex its inner box of side $2r'$ meets $K$ whenever $r<r'<1/2$. Testing each linear functional at a point in the box of a maximizing vertex and letting $r'\downarrow r$ gives $(1-2r)Q_n\subset K$.

If some point of $K$ has a coordinate above $1+4r$, its midpoints with the part of $(1-2r)Q_n$ having that coordinate at least $1-4r$ lie in $K\setminus Q_n$. Their volume divided by $|Q_n|$ is $2^{-n}r(1-2r)^{n-1}>2r^n$, since $(1-2r)/(2r)>7$ and $n\ge2$. This contradicts the second volume bound. Hence $K\subset(1+4r)Q_n$ by symmetry and $\tau\le 6r/(1-2r)\le8r$. Passing to the infimum gives $d(K)\ge(\tau/8)^n$. This bound holds also when $d(K)^{1/n}\ge1/16$ since $\tau\le10^{-6}/n$. Apply Theorem~\ref{th:body}.

For sharpness let $0<\epsilon<1/4$ and take
\[
 K_\epsilon=\{x\in Q_n:\textstyle\sum_i |x_i|\le n-\epsilon\}.
\]
The removed fraction is $a=\epsilon^n/n!$ by the $2^n$ corner simplices. The removed fraction of inertia is $3a(1+O(\epsilon))$, since all absolute coordinates there are at least $1-\epsilon$. Covariance is scalar by sign and permutation invariance, so
\[
 G(K_\epsilon)=(n+2)\log(1-a)-n\log(1-3a(1+O(\epsilon)))
 =(2n-2)a+O(n\epsilon a)
\]
with absolute error constants. We have $d(K_\epsilon)\le a$ and $\tau_\epsilon=\BM(K_\epsilon,Q_n)-1\le\epsilon/(n-\epsilon)$. For each fixed $n$ the examples eventually satisfy the hypotheses of Corollary~\ref{cor:near}. Its upper bound and the asymptotic give $d(K_\epsilon)\gtrsim a$ for small $\epsilon$. This proves the linear powers are optimal, and taking $\epsilon\downarrow0$ in each dimension shows the necessity of a factor of order at least $n$ in the upper bound.

Finally $\tau_\epsilon\ge\epsilon/(3n)$. Take any $s>0$ with $K_\epsilon\subset P\subset(1+s)K_\epsilon$, where $P$ is a centered parallelepiped. We may suppose $s<1/10$. Write
$P=\{x:|a_i\cdot x|\le1,\ 1\le i\le n\}$.
Since $(1+2s)e_j\notin P$, some row $v$ has $|v_j|>1/(1+2s)$. Testing on the point with $j$-th absolute coordinate one, all others $1-\epsilon$, and signs matching $v$, gives
\[
 |v_j|+(1-\epsilon)\sum_{k\ne j}|v_k|\le1 .
\]
The chosen rows for different $j$ must be distinct, since otherwise one row would give $(2-\epsilon)/(1+2s)<1$, which is impossible for $s<1/10$ and $\epsilon<1/4$. Thus every row has $\ell^1$ norm at most $1+2s\epsilon/(1-\epsilon)\le1+s$. Consequently $Q_n/(1+s)\subset P\subset(1+s)K_\epsilon$, giving $(1+s)^2\ge n/(n-\epsilon)$ and $s\ge\epsilon/(3n)$. Taking the infimum proves the claim. Together with the gap asymptotic this shows that no smaller exponent than $n$ works in the geometric lower bound in fixed dimension.
\end{proof}

\section{A radial comparison from two levels}

The next lemma assumes only that two level sets are close to each other, not that they are close to a cube. It will be used in dimension $2n$ to retain information on the density when we pass to a uniform measure.

\begin{lemma}\label{lem:ball}
Let $N\ge2$, $p=N+2$, and let $Y$ have an even log-concave density $w/Z$ in $\R^N$, with $w=e^{-V}$, $V:\R^N\to[0,+\infty]$ closed convex, $V(0)=0$ and $Z=\int w$. We set $Vw=0$ where $w=0$. Write $K_u=\{V\le u\}$. Suppose
\[
 0<s\le\frac1{16p},\qquad 0<h\le\frac1{32p},
 \qquad K_1\subset(1+h)K_s.
\]
The radial function
\[
 \rho_L(\theta)^p=p\int_0^\infty r^{p-1}w(r\theta)\,dr
 \qquad (|\theta|=1)
\]
defines a symmetric convex body satisfying
\begin{equation}\label{eq:ballfit}
 e^{-s/p}K_s\subset L\subset(1+2h)K_1,\qquad
 p(|L|-Z)\le 2\int Vw .
\end{equation}
In particular
\begin{equation}\label{eq:ballgap}
 G(Y)=G(L)+2\E V(Y)-p\log(|L|/Z)\ge G(L),
\end{equation}
strictly unless $Y$ is uniform on a symmetric convex body.
\end{lemma}

\begin{proof}
The sets $K_u$ for $u>0$ contain a neighborhood of zero by continuity there and are bounded by integrability and convexity. Outside $K_1$ the potential is at least the gauge of $K_1$, by convexity on rays. Thus $L$ has positive finite radii bounded away from zero and infinity, and $Vw$ is integrable with value zero where $V=+\infty$.

\emph{Convexity and moments.}
The convexity of $L$ is the case $p=N+2$ of Ball's theorem \cite[Theorem~5]{Ball}. We give a direct proof by a radial change of variables. For nonzero $x$ define
\[
 M(x)=\left(p\int_0^\infty r^{p-1}w(rx)\,dr\right)^{-1/p}
\]
and set $M(0)=0$. Take $M(x)=M(y)=1$, $0<t<1$ and $z=(1-t)x+ty\ne0$. Let $a,b$ be the increasing quantiles at $u\in(0,1)$ of the densities $pr^{p-1}w(rx)$ and $pr^{p-1}w(ry)$, respectively. On their open support intervals the densities are positive and continuous, so
\[
 p a^p w(ax)\frac{a'}a=p b^p w(by)\frac{b'}b=1 .
\]
Set $r=((1-t)/a+t/b)^{-1}$ and $\lambda=(1-t)r/a$. Then $1-\lambda=tr/b$ and
\[
 rz=\lambda ax+(1-\lambda)by,\quad
 r=\lambda a+(1-\lambda)b,\quad
 r'/r=\lambda a'/a+(1-\lambda)b'/b .
\]
Two applications of the arithmetic-geometric mean inequality and log concavity give
\[
 pr^p w(rz)\frac{r'}r
 \ge \left(pa^p w(ax)\frac{a'}a\right)^\lambda
 \left(pb^p w(by)\frac{b'}b\right)^{1-\lambda}=1 .
\]
Integration in $u$ gives $M(z)\le1$. Homogeneity and evenness now show that $M$ is a norm with unit ball $L$.

Since $p=N+2$, polar integration gives
\[
 \int_L xx^{\mathsf T}\,dx=\int xx^{\mathsf T} w(x)\,dx,\qquad \Cov(Y)=(|L|/Z)\Cov(U_L).
\] Substituting this and $h(Y)=\log Z+\E V(Y)$ gives the identity in \eqref{eq:ballgap}. The inequality follows from \eqref{eq:ballfit} by $\log u\le u-1$.

\emph{Choice of radial scale.}
On a fixed ray use the radius of $K_1$ as the unit, write $b=\rho_{K_s}/\rho_{K_1}\in[(1+h)^{-1},1]$, $\rho=\rho_L/\rho_{K_1}$, and use $V,w$ also for the rescaled profiles. The tangent to $x^{N/p}$ at one gives
\[
 \frac{\rho^N}N\le \frac1N+\frac{\rho^p-1}{p}.
\]
It follows that
\[
 p\left(\frac{\rho^N}N-\int_0^\infty r^{N-1}w(r)\,dr\right)
 \le p\int_0^\infty r^{N-1}(1-r^2)(\one_{\{r\le1\}}-w(r))\,dr .
\]
We bound the last expression by $2\int_0^\infty r^{N-1}V(r)w(r)\,dr$, strictly if that integral is positive.

\emph{Inside the unit radius.}
Put $U(r)=\min\{V(r),sr/b\}$ for $0\le r\le1$. Then $U(r)/r$ is nondecreasing for positive $r$, $U\le s(1+h)$, and $U=V$ up to $b$ since $V(b)\le s$. Positive correlation of $U/r$ with $r^2$ under the weight $r^N\,dr$ gives
\begin{align*}
 p\int_0^1 r^{N-1}(1-r^2)(1-e^{-U})\,dr
 &\le \frac{2p}{p+1}\int_0^1 r^{N-1}U\,dr\\
 &\le \frac{2p e^{s(1+h)}}{p+1}\int_0^1 r^{N-1}U e^{-U}\,dr .
\end{align*}
The final coefficient is strictly below two since $s(1+h)<1/(p+1)\le\log(1+1/p)$. In the layer $b\le r\le1$ we have $p(1-r^2)\le 2ph\le1/16$ and
\[
 e^{-U}-e^{-V}\le V-U,\qquad Ve^{-V}-Ue^{-U}\ge (V-U)/4 .
\]
Indeed $x e^{-x}$ is concave on $[0,1]$ and its secant from $U\le1/10$ to one has slope at least $1/e-1/10>1/4$. This proves the inner bound.

\emph{Outside the unit radius.}
If there is positive mass beyond one then $V(1)=1$ and $b<1$. By convexity the slopes of $V$ beyond one are at least $(1-s)/(1-b)\ge(1-s)/h$. Hence, for $k=N-1$ and $k=p-1$, the slopes of $\log(r^k w(r))$ there are at most $-1/(2h)$ on the support. For the probability proportional to $r^{N-1}w(r)\,dr$ on $r>1$, translating the tail integral by $u>0$ gives $\Prb(r-1>u)\le e^{-u/(2h)}$. Thus the mean of $r^2-1$ is at most $4h+8h^2\le5h$. Since $5ph<2$ and $V\ge1$ there, the outer estimate follows with strictness. When the ray ends at one there is no outer term.

Restoring the common factor $\rho_{K_1}^N$ and integrating proves the volume estimate, strictly if $\int Vw>0$. When this integral vanishes the law is uniform on its support. Finally, integration up to $b$ yields $\rho^p\ge b^p e^{-s}$. The bound $w\le1$ up to one and the slope bound for $k=p-1$ beyond one give $\rho^p\le1+2ph$. Taking roots proves both inclusions.
\end{proof}

\section{Linear stability for densities}\label{sec:density}

We prove Theorem~\ref{th:density}. The point of adding an independent cube of the same dimension is that its section volumes detect deviations of the density. We will recover a uniform approximation in the original space from an estimate on these volumes.

\subsection{A product in twice the dimension}
Both sides of the claim are invariant under invertible linear maps, so we may assume that $T=I$ in the hypothesis. Write $w=e^{-V}$ with $V(0)=0$, $Z=\int w$, and take $X$ of density $w/Z$. Put
\[
 \tau=10^{-6}/n,\qquad \eta=\tau/32,\qquad s=10^{-7}/n,\qquad p=2n+2.
\]
For $K_t=\{V\le t\}$ we have $Q_n/(1+\eta)\subset K_s\subset K_1\subset Q_n$. Let $Y=(X,U_{Q_n})$ with the second block independent. Its unnormalized density is $w(x)\one_{Q_n}(z)$, with integral $2^n Z$ and level sets $K_t\times Q_n$. Apply Lemma~\ref{lem:ball} in dimension $2n$, using $s\le1/(16p)$ and $\eta\le1/(32p)$. The resulting moment body $L$ satisfies
\begin{equation}\label{eq:productcubes}
 \alpha Q_{2n}\subset L\subset(1+2\eta) Q_{2n},
 \qquad \alpha=e^{-s/p}/(1+\eta).
\end{equation}
Set $B=|L|/2^n$. By the second moment identity and the entropy comparison in Lemma~\ref{lem:ball},
\begin{equation}\label{eq:productgap}
 G(X)=G(Y)=G(L)+2\Delta,\qquad
 \Delta=\E V(X)-\tfrac p2\log(B/Z)\ge0 .
\end{equation}
Here the independent uniform cube has gap zero. Also $B\le C Z$ by \eqref{eq:productcubes} and $Z\ge e^{-s}|K_s|$.

The logarithm of the ratio of the dilations in \eqref{eq:productcubes} is at most $s/p+3\eta<\tau/4<\log(1+\tau/2)$. Apply Proposition~\ref{prop:fit} to $L/(1+2\eta)$ with $t=\tau/2$. The signed permutations of the last $n$ coordinates preserve $L$. A linear map commuting with them is block diagonal with scalar second block, by reflections and permutations. Restoring scale, we obtain a centered parallelepiped $P$ in $\R^n$ and a positive number $b$ such that
\[
 |L\triangle(P\times b Q_n)|\lesssim |P|(2b)^n G(L),
 \qquad |\log b^n|\le1/10 .
\]
Indeed the matrix in the proposition differs from the identity by at most $16\tau$ in the induced infinity norm before restoring scale. In particular $|P|b^n\asymp B$, by comparing its image of $Q_{2n}$ with the dilations by $1\pm16\tau$.

Let $M$ be the horizontal projection of $L$. At $y\in M$ the vertical section is $a(y)Q_n$, since the radial integral defining the gauge depends on the vertical vector only through its maximum norm. The function $a$ is even and concave on $M$ and $a(0)=1$, so it is positive in the interior and nonincreasing along rays. Extend it by zero off $M$. In this notation
\begin{equation}\label{eq:sectionvariation}
 B=\int a(y)^n\,dy,\qquad
 E_0=\int|a(y)^n-b^n\one_P(y)|\,dy\lesssim B G(L) .
\end{equation}

\subsection{Recovering the horizontal density}

For $x$ in the interior of the support of $X$ put
\[
 A(x)=p\int_0^1 t^{p-1}w(tx)\,dt,\qquad
 \Gamma(x)=-\log A(x),\qquad y=x A(x)^{1/p}.
\]
We have $0\le\Gamma\le V$. Along the ray $x=r\theta$ the new radius to power $p$ is $p\int_0^r t^{p-1}w(t\theta)\,dt$. Thus the radial change increases strictly and fills the interior of $M$ on that ray, since the projection equals the central section. The gauge of $L$ at $(x,e_1)$ with $e_1$ a vertical unit coordinate is $A(x)^{-1/p}$. Hence $(y,A(x)^{1/p}e_1)$ is on the boundary of $L$, so $a(y)=A(x)^{1/p}$ by continuity of $a$ on the interior of $M$. Differentiating the radial integral and using polar volume in dimension $n$ gives
\begin{equation}\label{eq:radialpush}
 dy=w(x)a(y)^{n-p}\,dx,\qquad
 w(x)\,dx=a(y)^{n+2}\,dy,\qquad Z=\int a(y)^{n+2}\,dy.
\end{equation}
Endpoints have zero volume. Put $R(y)=V(y/a(y))-\Gamma(y/a(y))$ on the interior of $M$. We will bound the integral of this nonnegative function.

Let $\mu_0,\mu_1$ be the probability laws with densities $a^n/B$ and $a^{n+2}/Z$, respectively. By \eqref{eq:radialpush} the change of variables sends $X$ to $\mu_1$. Since $d\mu_1/d\mu_0=a^2 B/Z$,
\begin{equation}\label{eq:heightentropy}
 \int R\,d\mu_1=\Delta+\tfrac p2 D(\mu_1\Vert\mu_0),
 \qquad D(\mu_1\Vert\mu_0)=\int\log(d\mu_1/d\mu_0)\,d\mu_1 .
\end{equation}
To control the relative entropy use $\log v\le v-1$ at $v=B b^2/Z$, obtaining
\[
 Z D(\mu_1\Vert\mu_0)
 \le b^2\int_M a^n\psi(a^2/b^2)\,dy,\qquad
 \psi(v)=1-v+v\log v .
\]
Write $u=-n\log a$ on the interior of $M$. We have $\psi(e^{-t})\le C t^2$ for $t\ge-1$ by Taylor's formula near zero and boundedness for $t\ge1$. Taking $t=2(u+\log b^n)/n$, it suffices to estimate
\[
 \int_M e^{-u}(u+\log b^n)^2\,dy\lesssim E_0 .
\]
For $u\le1$ the integrand is at most $C|a^n-b^n\one_P|$, by the mean value theorem in $P$ and directly elsewhere. For $u>1$ the absolute difference is at least $e^{-u}$, as $b^n\ge 2/e$.

Let $J(t)=|\{y\in M:a(y)\ge e^{-t/n}\}|$. The function $J^{1/n}$ is concave for $t>0$ by concavity of $a$, convexity of the threshold and Brunn--Minkowski. Also $|M|\le2J(1)$ by \eqref{eq:productcubes}, since $\alpha\ge e^{-1/n}$ and $((1+2\eta)/\alpha)^n\le 2$. For $t\ge2$ this gives
\[
 J(t)-J(1)\le 2(t-1)(J(2)-J(1)).
\]
Indeed use the secant from 1 to 2 for the root, then compare derivatives of the $n$th power between $J(1)^{1/n}$ and $|M|^{1/n}$. Consequently
\[
 \int_{u>1}e^{-u}(u+\log b^n)^2\,dy
 \le\sum_{j\ge1}e^{-j}(j+2)^2(J(j+1)-J(j))
 \lesssim J(2)-J(1)\le e^2 E_0.
\]
This proves $Z D(\mu_1\Vert\mu_0)\lesssim E_0/n^2$. In particular
\begin{equation}\label{eq:radialerror}
 \int_M a^{n+2}R\,dy\lesssim Z\Delta+E_0/n .
\end{equation}

\subsection{Overlap with a uniform law}

Take $P_*=P/b$. By \eqref{eq:radialpush} and the bounded derivative of $t^{1+2/n}$ on $[0,\max(1,b^n)]$,
\[
 \left|Z-b^p\operatorname{vol}(P_*)\right|
 =\left|Z-b^{n+2}\operatorname{vol}(P)\right|\lesssim E_0 .
\]
For $y$ in $P$ and in the interior of $M$, put $x'=y/\max(b,a(y))$. This is an injective map into $P_*$ since its denominator is nonincreasing along rays. The radial volume derivative in dimension $n$ is at least $\max(b,a(y))^{-n}$, by differentiating on compact interior ray intervals where $a$ is Lipschitz and exhausting each ray. Since $w$ is nonincreasing along rays,
\[
 w(x')\ge w(y/a(y))=a(y)^p e^{-R(y)}.
\]
Thus
\[
 \int_{P_*}\min(w(x),b^p)\,dx
 \ge\int_{P\cap M}e^{-R(y)}
     \frac{\min(a(y),b)^p}{\max(a(y),b)^n}\,dy .
\]
For $0<a\le b$ the fraction is $a^{n+2}(a/b)^n$. For $a\ge b$ it is $b^{n+2}(b/a)^n$. In both cases it is at most $a^{n+2}$, with difference at most $C|a^n-b^n|$ by the same power derivative bound and $1-1/t\le t-1$ for $t\ge1$. The further loss from $1-e^{-R}$ is bounded by $C(Z\Delta+E_0/n)$ by \eqref{eq:radialerror}, and $\int_{y\notin P}a^{n+2}\,dy\le E_0$. Hence the overlap on the left is at least $Z-C(E_0+Z\Delta)$. Put $Z'=b^p\operatorname{vol}(P_*)$. The overlap of the two normalized densities $w/Z$ and $b^p\one_{P_*}/Z'$ is at least the integral on the left divided by $\max(Z,Z')$. This, the bound $|Z-Z'|\lesssim E_0$ and \eqref{eq:sectionvariation} and \eqref{eq:productgap} give
\[
 \TV(X,U_{P_*})\lesssim E_0/Z+\Delta\lesssim G(X).
\]
In the equality case the displayed estimate gives $X=U_{P_*}$ in law. Every uniform law on a centered parallelepiped has zero gap. This proves Theorem~\ref{th:density}.

\section{An upper bound from total variation}\label{sec:tvupper}
\begin{proof}[Proof of Theorem~\ref{th:upper}]
Let $f$ denote the density of $X$. Choose a centered parallelepiped $P$ with $\delta=\TV(X,U_P)<1/(3n)$, and use coordinates in which $P$ is the cube of covariance identity. Set
\[
 g=\one_P/|P|,\qquad V(x)=-\log(|P|f(x)).
\]
Since $f(0)\ge(1-\delta)/|P|$ by the mass of $P$ and even log concavity, $V(0)<1$. We claim
\[
 \E[(V(X)-1)_+]\le n\Prb(V(X)>1).
\]
Fix a direction $\theta$ and let $r(t)$ denote the radius of the sublevel $\{V\le 1+t\}$ on this ray for $t\ge0$. These radii are positive and finite by integrability and log concavity. The function $r$ is nondecreasing and concave by convexity of $V$, and locally Lipschitz up to zero since the threshold starts above the minimum. Under $x\mapsto V(x)-1$, the radial measure with density $v^{n-1}f(v\theta)$ on the part where $V>1$ is sent to a measure of density
\[
 |P|^{-1}e^{-1-t}r(t)^{n-1}r'(t),\qquad t>0 .
\]
This follows by differentiating $r(t)^n/n$ and multiplying by the density. The formula includes rays where the radius becomes constant. The ratio to the gamma density proportional to $e^{-t}t^{n-1}$ is nonincreasing, since $r(t)/t$ and $r'(t)$ are nonincreasing. Its covariance with $t$ under the gamma law is nonpositive. Hence the conditional mean on each ray of positive tail mass is at most $n$, proving the claim by integration.

On $0<V\le1$ we have $fV\le|g-f|$ inside $P$ by $e^u-1\ge u$, and also outside $P$. On $V>1$ we have $f\le|g-f|$. Thus
\[
 h(X)-\log|P|=\E V(X)\le (n+1)\int|g-f|=2(n+1)\delta .
\]
Since $(g-f)_+$ is supported on $P$, the matrix $M=\int xx^{\mathsf T}(g-f)_+\,dx$ has trace at most $3n\delta$. Evenness gives $\Cov(X)\succeq I-M$, and $\det(I-M)\ge1-\tr M$. Using $2\log|P|=n\log12$ and taking $\delta$ down to $d(X)$ gives
\[
 G(X)\le(4n+4)d(X)-\log(1-3n d(X)).
\]
For $d(X)\le1/(6n)$ use $-\log(1-v)\le2v$ on $[0,1/2]$ to get $G(X)\le12n d(X)$ for $n\ge2$.
\end{proof}

\section{A total variation neighborhood and weak convergence}

\begin{proof}[Proof of Corollary~\ref{cor:near}]
Put $Q=Q_n$, $s=10^{-7}/n$, $\eta=10^{-6}/(32n)$ and $r=\eta/8$. By an invertible linear change we may assume
\[
 \delta=\TV(X,U_Q)< \frac{s}{16}r^n.
\]
Let $F=|Q|f$ for the upper semicontinuous density $f$ of $X$. Both $\int_Q(1-F)_+\,dU_Q$ and $\int_Q(F-1)_+\,dU_Q$ are at most $\delta$. We first show that $F(0)<e^{s/2}$. On
\[
 A=\{x\in Q:F(x)\ge e^{-s/(4n)}\}
\]
the relative volume satisfies $|A|/|Q|\ge1-8n\delta/s>1/2$. If $F(0)\ge e^{s/2}$, log concavity gives $F((1-1/n)x)\ge e^{s/(4n)}$ for all $x\in A$. The contracted set has relative volume at least $1/8$, as $(1-1/n)^n\ge1/4$. This implies $\delta\ge s/(32n)$, a contradiction.

The set $B=\{x\in Q:F(x)\ge e^{-s/4}\}$ now lies in $K_s$, and its complement in $Q$ has relative volume at most $8\delta/s<r^n/2$. Every corner box of side $2r$ meets $B$. By testing each linear functional at a chosen point in the box at one of its maximizing vertices, we obtain $(1-2r)Q\subset K_s$.

If some $x\in K_1$ has first coordinate exceeding $1+2r$, take the part of $B$ with first coordinate at least $1-2r$. Its relative volume is at least $r/2$. The midpoints with $x$ lie outside $Q$ and in $K_1$, where $F\ge e^{-1}F(0)\ge e^{-1}(1-\delta)\ge1/4$. Thus $\delta\ge\Prb(X\notin Q)\ge 2^{-n}r/8$, impossible. The same argument in each signed coordinate yields $K_1\subset(1+2r)Q$. Rescale by $(1+2r)^{-1}$ and use $(1+2r)/(1-2r)\le1+\eta$ to apply Theorem~\ref{th:density}. The converse estimate comes from Theorem~\ref{th:upper}.

For the weak assertion it suffices to consider convergence to $U_Q$. Given $0<\epsilon<1$, put an open box of side $\epsilon$ just inside each vertex of $Q$. Their probabilities converge to their positive uniform masses, since the boundaries are null. Eventually each contains a point where $F\ge1-\epsilon$. As above their convex hull contains $(1-\epsilon)Q$ and log concavity gives the same bound there. Consequently the overlap with $U_Q$ is at least $(1-\epsilon)^{n+1}$. Letting $\epsilon$ decrease to zero proves total variation convergence in fixed dimension and hence the assertion.
\end{proof}

\section{Sharp local bounds in quadratic transport distance}\label{sec:transport}

For probability laws with finite second moments let
$W_2(Y,Z)^2=\inf \E|Y-Z|^2$, where the infimum is over couplings and the norm is Euclidean. We use the total squared cost in dimension $n$. Write $U=U_{Q_n}$ and set
\[
 \mathcal W(X)=\inf_{O\in\mathrm O(n)} W_2(X,\sqrt3\,O U),\qquad
 \Phi_n(v)=
 \begin{cases}
 v^{1+2/n},& n\ge3,\\
 v^2\log(e+1/v),& n=2
 \end{cases}
 \quad(v>0),\qquad \Phi_n(0)=0 .
\]
The reference cubes in $\mathcal W(X)$ have covariance identity.

\begin{theorem}\label{th:transport}
Let $X$ have an even log-concave density in $\R^n$, $n\ge2$, with covariance identity. For an absolute constant $C$,
\begin{equation}\label{eq:transTV}
 d(X)<\frac1{64n^2}\quad\Longrightarrow\quad
 \mathcal W(X)^2\le C\Phi_n(d(X)).
\end{equation}
In the total variation neighborhood $d(X)<(s/16)(\eta/8)^n$ of Corollary~\ref{cor:near}, with $s=10^{-7}/n$ and $\eta=10^{-6}/(32n)$, we also have
\begin{equation}\label{eq:transG}
 \mathcal W(X)^2\le C\Phi_n(G(X)).
\end{equation}
For each fixed $n$ neither right side can be replaced by a smaller order as its argument tends to zero, even for uniform laws on origin-symmetric convex bodies. In particular the logarithm in dimension two is necessary.
\end{theorem}

Thus in this neighborhood $G(X)\gtrsim \mathcal W(X)^{2n/(n+2)}$ for $n\ge3$. In dimension two we obtain $G(X)\gtrsim \mathcal W(X)/\sqrt{\log(e+1/\mathcal W(X))}$ for small positive $\mathcal W(X)$. The latter follows by monotonicity of $\Phi_2$ and $\Phi_2(v/\sqrt{\log(e+1/v)})\asymp v^2$ as $v\downarrow0$.

\subsection{Returning the exterior mass to the cube}

First let $Y$ have an even log-concave density $f$, without a covariance assumption, and suppose $\delta=\TV(Y,U)<1/(64n^2)$. We will prove
\begin{equation}\label{eq:transfixed}
 W_2(Y,U)^2\lesssim\Phi_n(\delta).
\end{equation}
Assume $\delta>0$, since otherwise the laws coincide. Write $Q=Q_n$, $F=2^n f$. On a subset of $Q$ of relative volume at least $3/4$, we have $F\ge1-4\delta$ by $\int_Q(1-F)_+\,dU\le\delta$. If $F(0)\ge e$, contracting this set by $1-1/n$ gives $\log F\ge1/n-8\delta\ge1/(2n)$ on relative volume at least $3/16$ by log concavity. This contradicts $\int_Q(F-1)_+\,dU\le\delta$. Hence $F\le F(0)\le e$ everywhere.

For either sign and each coordinate, $H(t)=\Prb(\pm Y_i>t)$ is log-concave. To see this directly put $V=-\log(f/f(0))$. For a positive integer $k$ the set of $(x,z)\in\R^n\times\R^k$ satisfying $V(x)/k+|z|\le1$ is convex. The volume of its intersection with $\{\pm x_i>t\}$ is log-concave in $t$ by Brunn--Minkowski. After division by the unit ball volume in dimension $k$, this volume is the integral of $(1-V/k)_+^k$ over the half-space. The integrand converges to $e^{-V}$ and is bounded by it, proving the assertion.

We have $H(1)\le\delta$ and $H(1-8\delta)\ge3\delta$ by comparison with $U$. Extrapolating the secant of $\log H$ when $H(1)>0$ and taking a union bound gives
\[
 \Prb(R>1+u)\le 2n\delta\,e^{-cu/\delta},\qquad
 R=\|Y\|_\infty,\quad u\ge0,\quad c=(\log3)/8 .
\]
Define $Z=Y$ for $R\le1$, $Z=Y/R^2$ for $1<R\le1+1/n$, and take $Z$ independently uniform on $Q$ on the remaining event. In the middle shell $|Y-Z|\le2\sqrt n(R-1)$. In the last region $|Y-Z|\le\sqrt n(R+1)$. Integrating the tail bound yields
\[
 \E|Y-Z|^2\lesssim n^2\delta^3+n^2\delta\,e^{-c/(n\delta)}\lesssim\delta^2.
\]
Indeed $\E(R-1)_+^2\lesssim n\delta^3$ and integrating the bound for $R$ above $1+1/n$ against $2(u+2)\,du$, including the initial boundary term, bounds $\E[(R+1)^2\one_{\{R>1+1/n\}}]$ by an absolute constant times $2n\delta\,e^{-c/(n\delta)}$. Use $e^{-x}\le Cx^{-4}$ and $n^2\delta\le1$ in the last inequality. The middle map reverses each radial interval and has absolute Jacobian determinant $R^{-2n}$ by polar integration. Thus the density of $Z$ relative to $U$ is at most $e+e(1+1/n)^{2n}+1$. Also $\TV(Z,U)\le2\delta$ because $Z$ differs from $Y$ on a set of probability at most $\delta$.

\subsection{A flow on the cube}

Write $1+g$ for the density of $Z$ relative to $U$, so that
$\int g\,dU=0$, $\|g\|_1\le4\delta$, $\|g\|_\infty\lesssim1$ and $\|g\|_2^2\lesssim\delta$ in the norms of $U$. For the Neumann heat semigroup $P_t=\exp(t\Delta)$ on $Q$ we claim
\begin{equation}\label{eq:transheat}
 W_2(Z,U)^2\le4\int_0^\infty\langle g,P_tg\rangle_{L^2(U)}\,dt .
\end{equation}
This is the analogue on the cube of the comparison of Peyre \cite[Theorem~1]{Peyre} between quadratic transport and the weighted negative Sobolev norm. We give a direct proof with a reparametrized linear interpolation of the densities.

First smooth the density by replacing $g$ by $P_\epsilon g$, which preserves nonnegativity of $1+g$ by even reflection of the interval heat flow. For this smooth version solve $-\Delta v=g$ with zero mean and zero normal derivative by the cosine expansion. For $0\le s<1$ define densities and fluxes relative to $U$ by
\[
 \rho_s=1+(2s-s^2)g,\qquad j_s=2(1-s)\nabla v .
\]
Then $\partial_s\rho_s+\operatorname{div}j_s=0$, with $j_s$ tangent to the faces. Up to any time strictly below one the velocity $j_s/\rho_s$ is smooth since $\rho_s\ge(1-s)^2$. Its flow stays in $Q$ and transports $U$ to $\rho_s\,dU$ by the continuity equation. Cauchy--Schwarz along each path bounds the expected squared displacement by
\[
 \int_0^1\int_Q\frac{|j_s|^2}{\rho_s}\,dU\,ds
 \le4\int_Q|\nabla v|^2\,dU
 =4\int_0^\infty\langle g,P_t g\rangle_{L^2(U)}\,dt .
\]
The last equality follows by integrating each exponential in the cosine expansion. Let $s\uparrow1$ and then $\epsilon\downarrow0$, using compactness of $Q$ and monotone convergence of the nonnegative spectral sum. This gives \eqref{eq:transheat}.

For $0<t\le1$ the interval kernel relative to uniform probability is bounded by
\[
 1+2\sum_{j\ge1}e^{-\pi^2 j^2 t/4}\le C_0/\sqrt t
\]
for an absolute $C_0>1$. The cube kernel is the product of these kernels. Using the $L^1$ and $L^2$ bounds separately, then the first positive eigenvalue for times beyond one, gives
\[
 \langle g,P_tg\rangle_{L^2(U)}\lesssim
 \begin{cases}
 \min\{\delta,\delta^2(C_0/\sqrt t)^n\},&0<t\le1,\\
 e^{-\pi^2(t-1)/4}\min\{\delta,\delta^2 C_0^n\},&t\ge1 .
 \end{cases}
\]
Set $t_0=C_0^2\delta^{2/n}$. If $t_0\ge1$ the whole integral is bounded by $C\delta\le C\delta t_0$. Otherwise the part up to $t_0$ costs at most $C\delta t_0$. On $[t_0,1]$ integrate $C\delta(t_0/t)^{n/2}$ to get at most $2C\delta t_0/(n-2)$ for $n>2$ and $C\delta t_0\log(1/t_0)$ for $n=2$. The last interval costs at most $C\delta t_0^{n/2}\le C\delta t_0$. This proves \eqref{eq:transfixed} by \eqref{eq:transheat} and the triangle inequality.

\subsection{Isotropic coordinates}

To deduce \eqref{eq:transTV}, take $A$ invertible with $\delta=\TV(X,U_{AQ})<1/(64n^2)$ and put $Y=A^{-1}X$. Then $\TV(Y,U)=\delta$. In any unit direction, the missing second moment relative to $U$ is at most $n\delta$, since $|x|^2\le n$ on $Q$. Hence
\[
 \Cov(Y)=(A^{\mathsf T}A)^{-1}\succeq(1/3-n\delta)I,\qquad
 \|A\|_{\mathrm{op}}\le2 .
\]
In the right singular basis of $A$ the standard deviations of $Y$ are $1/\sigma_i(A)$. The reverse triangle inequality in scalar $L^2$ in each coordinate, summed and minimized over couplings with $U$, gives
\[
 \sum_i\big(1/\sigma_i(A)-1/\sqrt3\big)^2\le W_2(Y,U)^2 .
\]
For the polar factorization $A=O(A^{\mathsf T}A)^{1/2}$ this implies
$\|A-\sqrt3 O\|_{\mathrm F}^2\le12 W_2(Y,U)^2$. Apply $A$ to a coupling of $Y,U$, then use the same $U$ for its two linear images to get
\[
 \mathcal W(X)\le2W_2(Y,U)+\|A-\sqrt3 O\|_{\mathrm F}/\sqrt3\le4W_2(Y,U).
\]
Use \eqref{eq:transfixed} and let $\delta\downarrow d(X)$ to obtain \eqref{eq:transTV}. The neighborhood of Corollary~\ref{cor:near} lies within the indicated range. There $d(X)\lesssim G(X)$, so \eqref{eq:transG} follows by monotonicity and $\Phi_n(Cv)\le C^2\Phi_n(v)$ for $C\ge1$.

\subsection{Sharpness after optimizing the orientation}

Fix $n$ and take the bodies $K_\epsilon$ in the proof of Proposition~\ref{prop:sharp}, obtained by imposing $\sum_i |x_i|\le n-\epsilon$ on $Q$. Write $a=\epsilon^n/n!$. We proved there that $d(K_\epsilon)$ and $G(K_\epsilon)$ are each of order $a$ for fixed $n$. The covariance is $(1/3+O(a))I$, so rescaling $U_{K_\epsilon}$ to covariance $I/3$ costs $O_n(a)$ in $W_2$. Denote the rescaled law by $\mu_\epsilon$. Here and below a subscript $n$ allows dependence on the fixed dimension.

For $n\ge3$ the part of $Q$ within Euclidean distance $\epsilon/(2\sqrt n)$ of a chosen vertex has uniform mass at least $c_n\epsilon^n$ and distance at least $\epsilon/(2\sqrt n)$ from $K_\epsilon$. Indeed the function $\sum_i|x_i|$ is $\sqrt n$-Lipschitz. Thus $W_2(U,U_{K_\epsilon})^2\ge c'_n\epsilon^{n+2}$.

For $n=2$ we use the $1$-Lipschitz map $x\mapsto|x-(1,1)|$. For $\epsilon\le r\le1$ the resulting distribution functions for $U$ and $U_{K_\epsilon}$ are
\[
 F(r)=\pi r^2/16,\qquad F_\epsilon(r)=\frac{F(r)-\epsilon^2/8}{1-\epsilon^2/2}.
\]
Indeed the quarter disk contains the entire cut at that vertex and misses the other three. The two radial distances have least squared coupling cost when paired by equal quantiles. To verify this, for any coupling of nonnegative variables $S,T$ with these laws write
\[
 \E ST=\int_0^\infty\!\!\int_0^\infty \Prb(S>u,T>v)\,du\,dv .
\]
The integrand is at most the smaller of the two tail probabilities. Applying both increasing quantile functions to one uniform random variable makes the two tail events nested for every $u,v$, attaining the bound. This maximizes $\E ST$ and hence minimizes $\E(S-T)^2$.

For $\epsilon\le r\le1/2$, the matching radius $s=F_\epsilon^{-1}(F(r))$ satisfies
\[
 s^2-r^2=\epsilon^2(2/\pi-r^2/2)\asymp\epsilon^2 .
\]
Indeed this formula gives $s\in[\epsilon,1]$ for small $\epsilon$, and $s\le C r$. Every coupling of the original vectors induces a coupling of their distances, so
\[
 W_2(U,U_{K_\epsilon})^2
 \gtrsim\int_\epsilon^{1/2}(\epsilon^2/r)^2\,dF(r)
 \gtrsim\epsilon^4\log(1/\epsilon).
\]
In both cases the rescaling cost in distance is of smaller order. Thus $W_2(U,\mu_\epsilon)^2\ge c_n\Phi_n(a)$ for small $\epsilon$.

Finally choose $O$ minimizing $W_2(\mu_\epsilon,OU)$ by compactness. Since $\mu_\epsilon$ converges to $U$ in $W_2$, every limit of minimizing matrices preserves $Q$ and hence permutes its signed face normals. Multiplying $O$ on the right by a suitable signed permutation leaves $OU$ unchanged in law and ensures $D=\|O-I\|_{\mathrm F}\to0$. For $i\ne j$ the moment of $x_i^3x_j$ vanishes under $\mu_\epsilon$ by reflection. With $Y=OU$, expansion using independence and orthogonality gives
\[
 \E Y_i^3Y_j=(1/5-3/9)\sum_k O_{ik}^3 O_{jk}.
\]
The polynomial $x_i^3x_j$ is Lipschitz on a common bounding ball in this dimension. The sum on the right equals $O_{ji}+O_n(D^2)$, and $O_{ii}-1=O(D^2)$ by orthogonality. Comparing moments in a coupling therefore gives
\[
 D\le C_n W_2(\mu_\epsilon,OU)+C_n D^2.
\]
For small $\epsilon$ we absorb the last term. Coupling $U$ and $OU$ by the same sample gives
\[
 W_2(\mu_\epsilon,U)\le W_2(\mu_\epsilon,OU)+D/\sqrt3
 \le (1+2C_n/\sqrt3)\,W_2(\mu_\epsilon,OU).
\]
Thus $W_2(\mu_\epsilon,OU)^2\ge c_n\Phi_n(a)$ for a possibly smaller $c_n>0$. Scaling both laws by $\sqrt3$ proves sharpness in \eqref{eq:transTV} and \eqref{eq:transG}, completing the proof of Theorem~\ref{th:transport}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\small
\begin{thebibliography}{99}
\bibitem{Ball}
K.~Ball, \emph{Logarithmically concave functions and sections of convex sets in $\R^n$}, Studia Math. \textbf{88} (1988), 69--84.
\href{https://doi.org/10.4064/sm-88-1-69-84}{doi:10.4064/sm-88-1-69-84}.
\bibitem{BB}
T.~Bisztriczky and K.~B\"or\"oczky, \emph{About the centroid body and the ellipsoid of inertia}, Mathematika \textbf{48} (2001), no.~1--2, 1--13.
\bibitem{FMS}
M.~Fradelizi and F.~Mar\'in Sola, \emph{Entropy, slicing problem and functional Mahler's conjecture}, Indiana Univ. Math. J. \textbf{75} (2026), no.~3, 825--843. Numbers and pages are cited from \href{https://arxiv.org/abs/2406.07406v1}{arXiv:2406.07406v1}.
\bibitem{Goel}
D.~Goel, \emph{The Sharp Slicing Conjecture for Symmetric Convex Bodies and Its Entropy Form Stand or Fall Together, Equality Cases Included}, Zenodo (2026), \href{https://doi.org/10.5281/zenodo.25664165}{doi:10.5281/zenodo.25664165}.
\bibitem{GoelB}
D.~Goel, \emph{Even Isotropic Log-Concave Laws Near the Cube Have Nearly the Cube's Entropy per Dimension, with Sharp Exponents}, Zenodo (2026), \href{https://doi.org/10.5281/zenodo.25670096}{doi:10.5281/zenodo.25670096}.
\bibitem{Kipp}
C.~Kipp, \emph{Isotropic constants and regular polytopes}, Adv. Math. \textbf{476} (2025), 110361. Numbers and pages are cited from \href{https://arxiv.org/abs/2407.01353v2}{arXiv:2407.01353v2}.
\bibitem{LedouxA}
M.~Ledoux, \emph{A simple analytic proof of an inequality by P.~Buser}, Proc. Amer. Math. Soc. \textbf{121} (1994), no.~3, 951--959.
\bibitem{LedouxB}
M.~Ledoux, \emph{Spectral gap, logarithmic Sobolev constant, and geometric bounds}, Surv. Differ. Geom. \textbf{9}, Int. Press, Somerville, MA, 2004, 219--240.
\bibitem{Peyre}
R.~Peyre, \emph{Comparison between $W_2$ distance and $\dot H^{-1}$ norm, and localization of Wasserstein distance}, ESAIM Control Optim. Calc. Var. \textbf{24} (2018), no.~4, 1489--1501, \href{https://arxiv.org/abs/1104.4631v2}{arXiv:1104.4631v2}.
\end{thebibliography}
\end{document}